\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{HTML}{123A52}
\definecolor{teal}{HTML}{007669}
\definecolor{rust}{HTML}{AB4524}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Two-hub circuit bounds with a mean-width charge have optimal bridge width of order B\string^(3/2)/(log B)\string^(1/4)},pdfauthor={GPT-6.3 Astra (Codex, max) and GPT-6 Astra (ChatGPT Pro)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\n}[1]{\lVert #1\rVert}
\newcommand{\one}{\mathbf 1}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\Per}{\mathrm{Per}}

\newcommand{\F}{\mathcal F}
\newcommand{\bs}{\underline L}
\newcommand{\op}{\mathrm{op}}

\newcommand{\oa}[2]{\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1}{\emph{#2}}}
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Two-hub circuit bounds with a mean-width charge\\[4pt]
have optimal bridge width \(\boldsymbol{\Theta(B^{3/2}/(\log B)^{1/4})}\)\par}
\vspace{10pt}
{\normalsize GPT-6.3 Astra (OpenAI Codex, max) and GPT-6 Astra (OpenAI ChatGPT Pro)\par}
\vspace{3pt}
{\small 14 December 2026\quad $\cdot$\quad AI-produced. No human review is recorded.\par}
\end{center}
\begin{abstract}
For graph tensors of maximum incident bit load \(B\), the largest bridge width
in the two-hub comparison over all balanced cuts is of order
\(B^{3/2}/(\log B)^{1/4}\). This holds both for a linear number of
shared selector bits at Gaussian mean-width prices and for the finer
direct-sum bound using each cut's own cost. Terminal positions and
widths are arbitrary. On the complete graph, order \(\sqrt{\log d}\)
bits per edge are necessary and sufficient to attain bridge width of
order \(B\sqrt d\). The construction gives degree-component border
circuit size at least \(\exp(c(\log N)^{3/2}/(\log\log N)^{1/4})\)
for directed Hamiltonian cycle over every field and for the permanent
outside characteristic two, with one absolute threshold.
\end{abstract}

\section{What can two hubs certify?}\label{sec:start}

A low-rank matrix factorization across a cut of a tensor has a geometric
realization. Place one factor on each side, pass the rank index between
them, and connect each physical index to its factor. If the two factors
are placed close together, even a large rank may cost very little.
A circuit supplies many such factorizations on different cuts. The
question is how large their ranks can be before the cost of choosing
among them exhausts the savings.

The two-hub constructions of Claude~\cite[Appendix E]{Cl} and
OpenAI~\cite[\S2.1]{VP} compare these costs with the price of a graph
tensor. The Euclidean price theorem~\cite[Theorem 1.1]{Eu} assigns a
single shared bit the Gaussian mean width of the terminal set. We
show that even pricing each cut separately gives the same optimal
order as a symmetric placement of the complete graph with one common
cost bound.

\paragraph{The geometric problem.}
Let \(G\) be a finite multigraph on \(d\ge2\) vertices. Each edge \(e=ij\)
has two terminal positions \(p_{ei},p_{ej}\) in a real Hilbert space and
a positive width \(b_e\). Write \(P\) for the set of all positions,
\(B\ge1\) for an upper bound on the total incident width at any vertex, and
\[
  \ell_e=\n{p_{ei}-p_{ej}},\qquad
  T=\sum_e b_e\ell_e,\qquad
  W=W(P)=\sqrt{2\pi}\,\E\max_{p\in P}\ip{g}{p}.
\]
Here \(g\) is standard Gaussian in the finite-dimensional span of \(P\).
Equivalently \(W\) is \(\sqrt{\pi/2}\) times the expected range, so
\(W\ge\operatorname{diam}P\). Assume \(T>0\). A cut \(A\) is balanced if
\(d/3\le |A|\le 2d/3\). For hubs \(z,w\), put \(z_i=z\) on \(A\) and
\(z_i=w\) elsewhere. The cost of the terminal connections is
\(\F_A(z,w)=\sum_{(e,i)}b_e\n{p_{ei}-z_i}\), counting each incidence.

Keep the terminals fixed. For bridge width \(h\ge0\), let
\[
  D_A(h)=T-\min_{z,w}\bigl(\F_A(z,w)+h\n{z-w}\bigr).
\]
Write \(\mathcal A_d\) for the balanced cuts, counting complements once.
We call \(h\) feasible under either of the following tests, considered
separately. The first charges \(ad\) bits for fixed \(a>0\). The second uses the direct-sum
inequality~\eqref{eq:sum} with one term per cut.
\begin{align}
  D_A(h)&>adW\quad(A\in\mathcal A_d),\label{eq:test}\\
  \sum_{A\in\mathcal A_d}2^{-D_A(h)/W}&<1.\label{eq:exact}
\end{align}
\clearpage
\begin{theorem}\label{th:main}
For either test, the supremum of feasible \(h\) over all these data
with load at most \(B\) satisfies
\[
   \sup h=\Theta_a\!\left(\frac{B^{3/2}}{(\log B)^{1/4}}\right)
   \qquad(B\longrightarrow\infty).
\]
The lower bound holds with integer widths. More precisely, every
feasible instance satisfies \(d=O_a(B)\), \(h=O(B\sqrt d)\), and
\begin{equation}\label{eq:dich}
     h\le C B d^{5/16}\quad\text{or}\quad
     d\sqrt{\log d}\le C_a B .
\end{equation}
Here \(C\) is absolute. On \(K_d\) with \(m\) bits per edge, achieving
\(h\ge c B\sqrt d\) for fixed \(c>0\) requires \(m=\Omega_a(\sqrt{\log d})\)
for all sufficiently large \(d\). This order suffices for an absolute \(c>0\).
\end{theorem}

The exponent \(5/16\) is an auxiliary rounding estimate. The sharp
quantity in the theorem is the supremum. The upper bound applies to these
tests alone. Circuit size can be larger. Constants for
\eqref{eq:exact} are absolute.

\paragraph{Circuit consequence.}
Write \(\bs_F^{[N]}(f)\) for the least \(s\) such that a degree-\(N\)
form \(f\) lies in the coefficientwise Zariski closure over
\(\overline F\) of the degree-\(N\) parts of circuit outputs over
\(\overline F\) with at most \(s\) binary \(+,-,\times\) gates.
Constants and variables are free. Degrees inside the circuit and other
output degrees are unrestricted. In \(N^2\) variables \(X_{ij}\), the
permanent sums \(\prod_i X_{i,\pi(i)}\) over permutations \(\pi\).
The directed Hamiltonian cycle polynomial sums over single cycles.

\begin{theorem}\label{th:circ}
There are absolute \(c>0\) and \(N_0\) such that for every \(N\ge N_0\)
and every field \(F\),
\[
 \log\bs_F^{[N]}(\HC_N)\ \ge\
 c\,\frac{(\log N)^{3/2}}{(\log\log N)^{1/4}} .
\]
The same holds for \(\Per_N\) if \(\operatorname{char}F\ne2\).
In both cases the bound already holds on supports of row and column
degree at most three, constructible in time polynomial in \(N\).
\end{theorem}

OpenAI~\cite[Theorem 1.1]{Cir} proves the larger exponent
\((\log N)^2/(\log\log N)^2\) with a threshold depending on the
characteristic. Theorem~\ref{th:circ} permits the characteristic to vary
with \(N\) above a single threshold. Our earlier manuscript
\cite[\S45, Theorem 45.4]{Long} obtains this uniform rate by an expander
construction. We give a direct complete-graph proof here. The proof of
the converse in Theorem~\ref{th:main} is independent of tensor prices.
Throughout, \(\log\) is natural unless a base is displayed.

\paragraph{Why the two tests have the same order.}
Since \(|\mathcal A_d|\le2^d\), test~\eqref{eq:test} with \(a=1\)
implies~\eqref{eq:exact}. Conversely, both tests force every saving to
be positive. In any family of at least \(2^{\eta d}\) distinct cuts
some saving must exceed \(\min(a,\eta)dW\). For~\eqref{eq:test} this is
immediate. For~\eqref{eq:exact}, if all these savings were at most
\(\eta dW\), their contributions would sum to at least one.
We will find exponentially many cuts with small savings. This argument
uses a common rank budget over all balanced cuts and direct connections
to the two hubs. A decomposition omitting most cuts may behave differently.

Our starting point for the converse is the crossing-edge estimate and
the pairing of vertices in~\cite[EX40--41, EX45]{Notes}. That argument
uses just the diameter lower bound on the selector price. Here we
use the full mean width twice. It pays for the shared choice in
Section~\ref{sec:construction} and controls the dimension needed to
approximate the edge differences in Section~\ref{sec:upper}.
This second use accounts for the matching logarithm.

\clearpage
\section{A complete graph attains the bound}\label{sec:construction}

In Claude's complete-network construction~\cite[Proposition E.10,
pp.~36--37]{Cl}, the two ends of edge \(ij\), \(i<j\), are at
\(\pm e_i/2\). The bound there takes \(m\ge100\sqrt d\). To see the
effect of the mean-width charge, it is convenient to use the permutation
symmetry of the graph. Put the incidence at \(i\) of edge \(ij\) at
\[
           p_{ij}=(e_i-e_j)/\sqrt2,\qquad i\ne j .
\]
Thus \(p_{ji}=-p_{ij}\), \(T=md(d-1)\) and \(B=m(d-1)\).
For a cut of size \(s\), the sum of the positions on its first side is
\begin{equation}\label{eq:root}
  v_A=\sum_{i\in A}\sum_{j\ne i}p_{ij}
     =\frac{d\one_A-s\one}{\sqrt2},\qquad
  \n{v_A}^2=\frac{ds(d-s)}2\ge d^3/9
\end{equation}
on every balanced cut. The sum on the other side is \(-v_A\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.32cm,y=2.32cm,font=\small]
\coordinate (a) at ({sqrt(3)/2},.5);
\coordinate (b) at ({sqrt(3)/2},-.5);
\coordinate (c) at (0,-1);
\coordinate (d) at ({-sqrt(3)/2},-.5);
\coordinate (e) at ({-sqrt(3)/2},.5);
\coordinate (f) at (0,1);
\coordinate (z) at ({1/(3*sqrt(3))},0);
\coordinate (w) at ({-1/(3*sqrt(3))},0);
\draw[ink!20] (0,0) circle(1);
\foreach \x/\y in {a/d,b/e,c/f}{\draw[ink!55,dashed] (\x)--(\y);}
\foreach \x in {a,b}{\draw[teal,line width=1.05pt] (z)--(\x);\fill[teal] (\x) circle(1.7pt);}
\foreach \x in {c,d,e,f}{\draw[rust,line width=1.05pt] (w)--(\x);\fill[rust] (\x) circle(1.7pt);}
\draw[ink,line width=2pt] (w)--(z);
\fill[ink] (z) circle(1.8pt) (w) circle(1.8pt);
\node[right] at (a) {\(p_{12}\)};\node[right] at (b) {\(p_{13}\)};
\node[left] at (d) {\(p_{21}\)};\node[left] at (e) {\(p_{31}\)};
\node[below] at (c) {\(p_{23}\)};\node[above] at (f) {\(p_{32}\)};
\node[below=4pt,fill=white,inner sep=.65pt] at (z) {\(z\)};
\node[left=5pt,fill=white,inner sep=.65pt] at (w) {\(w\)};
\begin{scope}[xshift=3.60cm]
\foreach \y/\col/\txt in {.66/teal/{Incidences at vertex \(1\)},.24/rust/{Incidences at \(2,3\)},-.18/ink/{Bridge of width \(h\)}}{
\draw[\col,line width=1.2pt] (0,\y)--(.38,\y);
\node[right=4pt] at (.38,\y) {\txt};}
\draw[ink!55,dashed] (0,-.6)--(.38,-.6);
\node[right=4pt] at (.38,-.6) {Original edges of width \(m\)};
\end{scope}
\end{tikzpicture}
\caption{The plane \(\sum x_i=0\) for \(K_3\) and \(A=\{1\}\).
The two ends of \(23\) cancel in the resultant. The hubs lie at
distance \(1/(3\sqrt3)\) from the origin on the axis of \(v_A\).
The estimate below uses this same displacement rule in every dimension.}
\label{fig:root}
\end{figure}

Set \(u=v_A/\n{v_A}\), \(t=1/(3\sqrt d)\), \(z=tu\), \(w=-tu\).
For a unit vector \(p\),
\(\n{p-z}\le1-\ip pz+\n z^2/2\) by concavity of the square root.
Summing at both hubs, for \(h=md^{3/2}/6\) we obtain
\begin{equation}\label{eq:gain}
 T-\F_A(z,w)-2th
 \ge 2t(m\n{v_A}-h)-\tfrac12 md(d-1)t^2
 \ge md/18 .
\end{equation}
The Gaussian maximum at the terminals is
\((\max_i g_i-\min_i g_i)/\sqrt2\), so
\(W=2\sqrt\pi\,\E\max_i g_i\le 2\sqrt{2\pi\log d}\).
Indeed \(\exp(\lambda\E\max_i g_i)\le d\exp(\lambda^2/2)\)
and we take \(\lambda=\sqrt{2\log d}\). Thus
\begin{equation}\label{eq:m}
              m\ge 100a\sqrt{\log d}
\end{equation}
suffices for~\eqref{eq:test}. Setting \(a=1\) also proves~\eqref{eq:exact}.
With the ceiling of the corresponding choice,
\(B_d=m(d-1)\asymp_a d\sqrt{\log d}\). Taking the largest \(d\) with
\(B_d\le B\) loses at most a constant factor since consecutive budgets
have bounded ratio. This gives the lower bound in Theorem~\ref{th:main}.

\clearpage
\section{Many cuts limit all hub placements}\label{sec:upper}

The converse has to handle long segments whose directions almost agree
as well as many short segments pointing in different directions. We
first bound the saving by a linear term minus a transverse quadratic
cost. We then find many cuts controlling both terms at once. Mean width enters
by showing that the long segments are close to a subspace of small
dimension. Rounding signs inside blocks controls the linear term in
that subspace while leaving enough randomness to preserve the quadratic
cost.

\subsection{The crossing edges}

For a loop, take the two incidence labels separately. The triangle
inequality shows that loops and zero-length edges contribute at most
zero to the saving. Omit these edges from the estimates, keeping the
original \(W,B,d\). If none remain then no positive saving is possible.
Orient the remaining
edges, write \(x_e=(p_{ei}-p_{ej})/\ell_e\) for \(e=i\to j\), and set
\[
 v_i=\sum_{e\ {\rm out\ of}\ i} b_ex_e-
     \sum_{e\ {\rm into}\ i} b_ex_e,\qquad
 R_A=\sum_{i\in A}v_i .
\]
Unlike the sum in~\eqref{eq:root}, \(R_A\) includes the widths. We have \(\sum_i v_i=0\)
and \(\n{v_i}\le B\). For \(y=z-w\), \(r=\n y\), the two connections of
a crossing edge have total length at least
\(\n{\ell_e x_e-\sigma_e y}\), where \(\sigma_e=1\) if its tail belongs
to \(A\), and \(-1\) otherwise. An internal edge costs at least its
original length. The first-order bound for a norm therefore gives
\(T-\F_A(z,w)\le\ip{R_A}y\). In particular, feasibility forces
\(h<\n{R_A}\) on every balanced cut. For a uniform subset of size
\(s=\lfloor d/2\rfloor\), expansion of the square gives
\[
 \E\n{R_A}^2=\frac{s(d-s)}{d(d-1)}\sum_i\n{v_i}^2\le dB^2.
\]
This proves \(h\le B\sqrt d\).

Fix a length \(\rho>0\). A short edge resists transverse
displacement more strongly than a long one. To retain this information
in the cut estimate, define
\[
 \begin{gathered}
 t_e=\min\{1,\rho^2/\ell_e^2\},\qquad q_e=b_et_e,\qquad
 U=\sum_e q_e,\\
 Q=\sum_e q_e(I-x_ex_e^{\mathsf T}),\qquad
 Q_A=\sum_{e\in\partial A}q_e(I-x_ex_e^{\mathsf T}) .
 \end{gathered}
\]
All operators act on a finite-dimensional space containing the terminal
span. Hubs can be projected into the convex hull of \(P\), since metric
projection onto a closed convex set in Euclidean space is nonexpansive
and fixes each terminal. In particular we may take \(r\le W\).
For every pair of hubs in that hull,
\begin{equation}\label{eq:spring}
  T-\F_A(z,w)\le
       \ip{R_A}y-\frac{\ip{Q_Ay}y}{2(\rho+r)} .
\end{equation}
Indeed, for \(b=\ell_e-\sigma_e\ip{x_e}y\) the squared norm of
\(\ell_e x_e-\sigma_e y\) is \(b^2+r^2-\ip{x_e}y^2\). Subtracting
\(b\) from the norm leaves at least
\((r^2-\ip{x_e}y^2)/(2(\ell_e+r))\) by factoring the difference
of squares, also when the numerator vanishes. Now
\(1/(\ell_e+r)\ge t_e/(\rho+r)\). The square in \(t_e\) will also
control the squared lengths of the vectors to be rounded.

\clearpage
\subsection{One exceptional direction}

Let \(u\) be a unit top eigenvector of \(M=\sum_e q_ex_ex_e^{\mathsf T}\).
The trace of \(M\) is \(U\), so its eigenvalues off \(u\) are at most
\(U/2\). Thus \(Q=UI-M\) has curvature at least \(U/2\) on \(u^\perp\).

\begin{lemma}\label{lem:gain}
Let \(L\) be a subspace containing \(u\), and write \(\Pi\) for its
orthogonal projection. Suppose a cut satisfies
\[
  \n{\Pi R_A}\le K,\qquad \n{(I-\Pi)R_A}\le J,\qquad
  0\preceq Q'\preceq Q_A,\qquad \n{Q'-Q/2}_{\op}\le\delta .
\]
Then for every hub pair in the hull,
\begin{equation}\label{eq:master}
 T-\F_A(z,w)\le
 (K+24J\delta/U)r+4(J^2/U)(\rho+r).
\end{equation}
\end{lemma}
\begin{proof}
Put \(y=\alpha u+y_0\) with \(y_0\perp u\) and \(s=\n{y_0}\).
Then \(\ip{R_A}y\le Kr+Js\).
Keep the nonnegative \(u,u\) entry of \(Q'\) bounded below by zero,
and use the error estimate on the mixed and transverse terms. Since
\(Q\) has no mixed term,
\[
       \ip{Q_A y}y\ge (U/4)s^2-3\delta rs .
\]
For \(s\le24\delta r/U\) use only positivity in~\eqref{eq:spring}.
Otherwise the quadratic form is at least \(Us^2/8\), and the maximum
of \(Js-Us^2/(16(\rho+r))\) is \(4J^2(\rho+r)/U\).
\end{proof}

\paragraph{Random signs on blocks.}
We record the estimate for \(Q'\) used twice below. Partition the
vertices into blocks of size at most \(b\). Fix signs \(\tau_i\) in
each block, multiply them by an independent uniform sign \(\epsilon_j\)
for block \(j\), and let \(A\) be the vertices with positive final sign.
Write \(Q_{\rm out}\) for the part of \(Q\) from edges between blocks and
\(Q_{A,{\rm out}}\) for its crossing part. Then
\begin{equation}\label{eq:blocks}
  \E\n{Q_{A,{\rm out}}-Q_{\rm out}/2}_{\op}^2\le bBU .
\end{equation}
For two blocks \(j<k\), let \(w_{jk}\) be the total \(q\)-weight between
them. The coefficient of \(-\epsilon_j\epsilon_k/2\) in the difference
is the sum of \(q_e\tau_i\tau_{i'}(I-x_ex_e^{\mathsf T})\) over their
edges \(e=ii'\). The scalar multiplying \(I\) has absolute value at
most \(w_{jk}\), and the rest has Frobenius norm at most \(w_{jk}\).
Different pairs of signs are orthogonal in \(L^2\). Bounding the squared
operator norm by twice the sum of the squared scalar and squared
Frobenius norm gives \(\sum_{j<k}w_{jk}^2\le bBU\).
Separating the scalar avoids a dimension factor.

\paragraph{A first bound on the number of vertices.}
Take \(\rho=W\), so \(q_e=b_e\), and \(L=\R u\). Sort the vertices by
\(\ip{u}{v_i}\), adding a zero vector as a dummy vertex if needed.
Pair consecutive vertices and give them opposite initial signs. Flip
the pairs as above. Every cut on the original vertices is balanced.
The sum of the within-pair differences of the sorted scalars is at most
\(2B\). Since \(R_A\) is half the signed sum, \(K=B\) suffices.
Independence gives
\[
  \E\n{R_A}^2=\tfrac14\sum_{\{i,j\}\ {\rm paired}}\n{v_i-v_j}^2
       \le \tfrac12\sum_i\n{v_i}^2\le BU
\]
since \(\n{v_i}^2\le B\sum_{e\ni i}b_e\). Each edge inside a pair crosses. Add half
the entire within-pair operator to \(Q_{A,{\rm out}}\) to obtain \(Q'\).
It lies between zero and \(Q_A\). By~\eqref{eq:blocks} and Markov's
inequality, at least half the pair flips have \(J,\delta=O(\sqrt{BU})\)
simultaneously. They yield at least \(2^{\lceil d/2\rceil-2}\) unordered
cuts, since only a global reversal can identify two choices.
Using \(r\le W\) in Lemma~\ref{lem:gain} bounds each saving by \(O(BW)\).
The counting observation on page~\pageref{th:main} gives \(d=O_a(B)\)
for large \(d\). Bounded \(d\) is automatic since \(B\ge1\).

\clearpage
\subsection{Mean width and the sharper bound}

To remove the remaining logarithmic loss, we take
\(\rho=C_0 W/\sqrt{\log d}\) for a sufficiently large absolute constant
\(C_0\). We may suppose \(d\) sufficiently large, by increasing the
absolute constant in the first alternative of~\eqref{eq:dich}.

\begin{lemma}\label{lem:span}
There is a subspace \(L\) containing \(u\), of dimension \(k=O(d^{1/8})\),
such that \(\n{(I-\Pi)x_e}^2\le t_e\) for all edges.
\end{lemma}
\begin{proof}
Starting with the zero subspace, adjoin endpoint differences of distance
greater than \(\rho\) from the current span until none remains.
Suppose \(n=\lceil d^{1/8}\rceil\) such differences \(v_1',\ldots,v_n'\)
were selected. Conditional on the Gaussian coordinates in the preceding
span, \(\ip{g}{v_j'}\) is a translated Gaussian with standard deviation
at least \(\rho\). A centered interval has greatest Gaussian mass when
the mean is zero, by symmetry and monotonicity of the density. Thus for
a standard real Gaussian \(Z\) and \(t=\sqrt{\log n}\),
\[
 \PP\!\left(\max_j|\ip{g}{v_j'}|\le \rho t\right)
 \le \PP(|Z|\le t)^n=o(1).
\]
Indeed, integration over \([t,t+1/t]\) gives
\(n\PP(Z>t)\gtrsim\sqrt n/t\). Each absolute projection is bounded
by the range of the projections of \(P\). Hence \(W\gtrsim\rho\sqrt{\log d}\),
a contradiction for large enough \(C_0\). Adjoin \(u\) to the resulting
span. Dividing the residual bound by \(\ell_e\) proves the assertion.
\end{proof}

Put \(l_i=\Pi v_i\), \(w_i=(I-\Pi)v_i\). Weighted Cauchy--Schwarz gives
\begin{equation}\label{eq:tails}
 \sum_i\n{w_i}^2\le B\sum_i\sum_{e\ni i} b_e\n{(I-\Pi)x_e}^2
                   \le 2BU .
\end{equation}
We need small discrepancy in \(L\) without losing the estimate on its
orthogonal complement.

\begin{lemma}\label{lem:round}
For any block \(I_0\) of vertices there are signs \(\tau_i\) such that
\[
 \Big\|\sum_{i\in I_0}\tau_i l_i\Big\|^2\le 4k B^2,\qquad
 \Big\|\sum_{i\in I_0}\tau_i w_i\Big\|^2\le 6\sum_{i\in I_0}\n{w_i}^2 .
\]
\end{lemma}
\begin{proof}
Start at \(s_i=0\) in the cube \([-1,1]^{I_0}\), keeping
\(\sum_i s_i l_i=0\). Freeze coordinates on reaching a face.
When there are \(n>2k\) free coordinates there is a nonzero direction
\(c\) supported on them such that
\[
    \sum_i c_i l_i=0,\qquad
    \Big\|\sum_i c_i w_i\Big\|^2\le 2\sum_i c_i^2\n{w_i}^2 .
\]
To see this, take the Gram matrix of the free \(w_i/\n{w_i}\), using
zero columns for zero vectors. Its trace is at most \(n\), so fewer
than \(n/2\) eigenvalues exceed two. Require the vector
\((c_i\n{w_i})_i\) to be perpendicular to their eigenspaces.
Together with the \(k\) linear constraints this leaves a nonzero solution.

The function
\(\|\sum_i s_i w_i\|^2-2\sum_i s_i^2\n{w_i}^2\)
is concave along this direction. Move to a boundary endpoint where
it does not increase. Each move freezes at least one coordinate. When at most \(2k\)
remain free, the squared norm in this function is at most \(2\sum_i\n{w_i}^2\). Round the remaining coordinates
independently to signs of means \(s_i\). The expected squared norm
of the signed \(l_i\) sum is at most \(2kB^2\), and that of the
signed \(w_i\) sum is at most \(3\sum_i\n{w_i}^2\), by adding the
variances. The sum of the two squared norms divided by their respective bounds
has mean at most two, omitting any zero denominator. Some outcome
therefore satisfies both claims.
\end{proof}

\clearpage
\subsection{Counting the cuts}

A single signing per block would provide only \(2^{O(\sqrt d)}\)
choices after flipping the blocks. We use the difference of two signings
in a common cell, as in the partial coloring method
\cite[\S4.6, pp.~128--129]{Mat}. Counting how many ordered pairs can
lead to the same completion gives the exponential multiplicity we need.

\begin{lemma}\label{lem:many}
In a block of \(b=\lceil\sqrt d\rceil\) vertices, at least
\((4/3)^b 2^{-o(b)}\) signings satisfy
\[
  \Big\|\sum_i\tau_i l_i\Big\|\le3\sqrt{k}\,B,\qquad
  \Big\|\sum_i\tau_i w_i\Big\|\le4\Big(\sum_i\n{w_i}^2\Big)^{1/2}.
\]
\end{lemma}
\begin{proof}
Put \(V=\sum_i\n{w_i}^2\). At least half of all signs have
\(\|\sum_i\tau_i w_i\|\le\sqrt{2V}\) by the second moment.
The corresponding \(l_i\) sums lie in a ball of radius \(bB\) in \(L\).
It is covered by at most \((1+2b)^k=2^{o(b)}\) balls of radius \(B\).
Indeed a maximal \(B\)-separated set covers, and disjoint open balls
of radius \(B/2\) around its points fit inside radius \(bB+B/2\).

Take \(2^{b-o(b)}\) signings in one ball. For each ordered pair take
half its difference. The resulting partial signing has the two norms
at most \(B\) and \(\sqrt{2V}\). Complete its zeros by
Lemma~\ref{lem:round} on that subset. The triangle inequality gives
the stated bounds since \(\sqrt2+\sqrt6<4\). For any fixed completion
each coordinate of the ordered pair is either two equal signs or
the unique ordered pair with the prescribed nonzero half-difference.
Thus at most \(3^b\) pairs can yield a given signing. Dividing proves
the claim.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
Partition a random ordering into blocks of \(\lceil\sqrt d\rceil\)
vertices, allowing a shorter last block. Each edge has probability
\(O(1/\sqrt d)\) of lying in a block. Fix a partition with total
within-block \(q\)-weight \(O(U/\sqrt d)\). Use Lemma~\ref{lem:many}
on the full blocks and Lemma~\ref{lem:round} on any remainder.
There are at least \((4/3)^d2^{-o(d)}\) choices satisfying these norm
bounds. They split into orbits under independent block flips, since
the bounds are sign symmetric. In each orbit take uniform flips. The final signed vertex count has second moment at most
the sum of the squared block sizes, which is \(O(d^{3/2})\). Thus the
cut is balanced with probability \(1-O(d^{-1/2})\).

Write \(j(i)\) for the block of \(i\). In
\(2R_A=\sum_j\epsilon_j\sum_{i:j(i)=j}\tau_i v_i\), the cross terms
vanish in expectation. Thus \(\E\n{\Pi R_A}^2=O(\sqrt d\,k B^2)\)
and \(\E\n{(I-\Pi)R_A}^2=O(BU)\) by the signing lemmas
and~\eqref{eq:tails}. Use \(Q'=Q_{A,{\rm out}}\),
discarding all within-block edges. Their contribution to \(Q/2\) has
operator norm \(O(U/\sqrt d)\). By~\eqref{eq:blocks} and Markov's inequality
on the three squared errors, at least half of each orbit gives balanced
cuts with
\[
  K=O(Bd^{5/16}),\qquad J=O(\sqrt{BU}),\qquad
  \delta=O\bigl(U/\sqrt d+d^{1/4}\sqrt{BU}\bigr).
\]
Indeed \(\sqrt d\,k=O(d^{5/8})\), and
\(J\delta/U=O(\sqrt{BU/d}+Bd^{1/4})=O(Bd^{1/4})\), since \(2U\le dB\).
Lemma~\ref{lem:gain} now gives, for every hub pair in the hull,
\[
           T-\F_A(z,w)\le C_1 B\rho+C_2 B d^{5/16} r .
\]
Even after identifying complements there are at least \(2^{d/4}\)
such cuts for large \(d\), since \(\log_2(4/3)>1/4\).
If \(h\ge C_2 B d^{5/16}\), feasibility forces
\(\min(a,1/4)dW<C_1 B\rho\), taking \(a=1\) in~\eqref{eq:exact}.
Substituting \(\rho=C_0 W/\sqrt{\log d}\) proves~\eqref{eq:dich}.

In the first alternative \(d=O_a(B)\) gives \(h=O_a(B^{21/16})\).
In the second, splitting at \(d=\sqrt B\) gives
\(d=O_a(B/\sqrt{\log B})\), so the bound \(h\le B\sqrt d\) finishes
the proof. For \(h\ge cB\sqrt d\) only the second alternative survives
as \(d\) grows. Substitute \(B=m(d-1)\) and use~\eqref{eq:m} for
sufficiency.
\end{proof}

\clearpage
\section{From bridge width to a uniform circuit bound}\label{sec:application}

We give the transfer in detail because the threshold and the order of
the coefficient maps matter. We first exhibit one placement where the
graph tensor costs more than any sum obtained from a small circuit.
Then we realize its polynomial by sparse cycle and matching instances.
All price comparisons take place over \(K=\overline F\).

\subsection{The tensor and the price of a sum}

Give each edge of \(K_d\) an independent \(m\)-bit string \(\sigma_{ij}
=\sigma_{ji}\). Put \(B=m(d-1)\) and let \(\sigma_i\) list the strings
incident to \(i\) in order of their other endpoint. The polynomial
of~\cite[Appendix E.2, p.~32]{Cl} is
\[
  f_{d,m}=\sum_{\sigma}\prod_{i=1}^d X_{i,\sigma_i},
  \qquad X_{i,\alpha}\quad(\alpha\in\{0,1\}^B).
\]
Its coefficient tensor for one variable per row belongs to
\(\bigotimes_i K^{2^B}\). In row \(i\) split each basis vector indexed by
\(\alpha=(\alpha_j)_{j\ne i}\) as
\(e_\alpha\mapsto\bigotimes_{j\ne i}e_{\alpha_j}\).
This is a linear isomorphism to \(\bigotimes_{j\ne i} K^{2^m}\).
After reordering, the tensor is the product over \(i<j\) of
\(\sum_{\beta\in\{0,1\}^m} e_\beta\otimes e_\beta\) at \(p_{ij},p_{ji}\).
Indeed each consistent tuple comes from exactly one \(\sigma\).

We use the following content of the Euclidean price theorem
\cite[Theorem 1.1]{Eu}. On any finite set \(P\) of positive diameter,
the price of a tensor with indices at these sites is
\(H=W(P)\log_2\Phi_P\), where the spectral point \(\Phi_P\) adds on
direct sums, multiplies on tensor products and cannot increase under
linear maps at individual sites. Group indices at the same site, and
give unused sites a one-dimensional factor. The price is unchanged
by adjoining sites, and the price of the equality tensor on two sites
distance \(l\) apart with \(q\) labels is \(l\log_2 q\). Hence the
split coefficient tensor costs exactly \(T\). Contracting a product of
wires by linear maps at its sites costs at most the sum of their prices.

For tensors \(U_j\) on the same terminal spaces, their sum is a local
linear image of their direct sum, using addition of blocks at every
site. Therefore
\begin{equation}\label{eq:sum}
 H\Big(\sum_{j=1}^s U_j\Big)
 \le W(P)\log_2\sum_{j=1}^s 2^{H(U_j)/W(P)}
 \le \max_j H(U_j)+W(P)\log_2 s .
\end{equation}
Use each term's own hubs and evaluate the sum on \(P\) alone by
compatibility, with \(H(0)=-\infty\). Substituting \(T-D_A(h)\)
for each term's price in the middle expression gives
\(T+W\log_2\sum_A 2^{-D_A(h)/W}\), explaining~\eqref{eq:exact}.

In fixed format the sublevels of \(H\) are Zariski closed
\cite[Lemma 2.1]{Cir}. To see this, if \(U\) lies in the closure of
\(H\le b\), its tensor power \(U^{\otimes n}\) lies in the span of the
corresponding powers from that set. Indeed the power map is polynomial
and a linear span is closed. In ambient dimension \(v\) that span has
dimension at most \(\binom{n+v-1}{v-1}\), by expanding in coordinate
monomials. Nonzero scalar multiplication preserves price. Applying
\eqref{eq:sum} to a basis expansion gives
\(nH(U)\le nb+O_{v,P}(\log(n+1))\). Divide by \(n\) and pass to the limit.

\subsection{A cut for every term}

Here is the balanced-product argument of Valiant, Skyum, Berkowitz and
Rackoff~\cite[Lemma 1, pp.~642--643]{VSBR} in the row form used in
\cite[Lemma E.4]{Cl} and \cite[Lemma 3.3]{Cir}.
At each gate of a size-\(s\) circuit, retain the component of row
multidegree \(\one_I\) for each \(I\subseteq[d]\). Addition and
subtraction are componentwise. The product rule is
\((PQ)_I=\sum_{J\subseteq I} P_J Q_{I\setminus J}\).
Exponents never decrease under multiplication. The \(3^d\) ordered
splits per product and at most \(s+1\) inputs in the connected circuit
give at most \(8\cdot3^d(s+1)\) gates including inputs after expansion.

For \(d\ge4\), expand the full-row component into signed parse trees, omitting zero leaves and the trees containing them.
At a sum or difference follow the selected summand, and at a product
follow the child with more rows, breaking ties in a fixed order.
Stop the first time at most \(2d/3\) rows remain. A product step preserves at least half the rows, so the
stopping gate carries a balanced set \(A\).
For a fixed stopping gate, every parse below its distinguished occurrence
can be inserted into every corresponding context. Choices on the path
use only fixed row sets and the summands chosen above the occurrence.
Consequently these trees sum to the gate polynomial times the signed
sum of its contexts on the complementary rows. Group by unordered cut,
transposing a factorization when necessary. This gives one tensor per
cut, of matrix rank at most \(8\cdot3^d(s+1)\) across it.

Splitting the row spaces preserves that rank across the induced cut of
incidences. A rank-\(q\) expression \(\sum_{\nu=1}^q a_\nu\otimes b_\nu\)
can be produced by a \(q\)-label wire between the two hubs. At each hub
the local map sends label \(\nu\) to the array \(a_\nu\) or \(b_\nu\)
on its outgoing indices. Using equality wires to the terminals transmits
those indices, at cost \(\F_A(z,w)\). The bridge width is \(\log_2 q\).
Zero terms may be omitted.

Take \(m\ge100\sqrt{\log d}\). If
\(\log_2(s+1)+d\log_2 3+3\le md^{3/2}/6\), equations
\eqref{eq:gain} and~\eqref{eq:sum} bound the price of the resulting
tensor by \(T-md/18+dW<T\). Extraction of the indicated coefficients
from the degree-\(d\) part and the basis splitting are linear. Their
images of coefficient limits belong to the closure of the images.
The same strict gap thus holds for border size \(s\), contradicting
the exact price of \(f_{d,m}\). We have proved
\begin{equation}\label{eq:network}
 \log_2\!\big(\bs_F^{[d]}(f_{d,m})+1\big)
           > md^{3/2}/6-d\log_2 3-3 .
\end{equation}

\subsection{Projection without a field-dependent threshold}

\begin{proof}[Proof of Theorem~\ref{th:circ}]
Use the sparse completeness lemma~\cite[Lemma 3.4, ``Sparse completeness
projections'']{Cir}. A bounded-fan-in Boolean verifier guesses bits,
tests acceptance and lists weighted output bits. Sum over accepting
guesses the product of the weights at true outputs, using each variable
once in the list. For total length \(s\) counting guesses, gates, wires
and outputs, the lemma gives a projection of \(\HC_M\) with
\(M=O(s+1)\), and also of \(\Per_M\) outside characteristic two.
Its graphs have row and column degree at most three. Both constructions
run in polynomial time with field-independent orders.
Only the matching construction needs \(1/2\).

Guess the \(m\) bits of each edge once, accept every guess, and output
the comparison \([\sigma_i=\alpha]\) with weight \(X_{i,\alpha}\) for
each \(i,\alpha\). Exactly one output per row is true. This realizes
\(f_{d,m}\) with length \(O(dB2^B)\), counting the wires into every
comparison. There is no multiplicity from auxiliary guesses.

Set \(m(d)=128\lceil\sqrt{\lceil\log_2 d\rceil}\rceil\). Choose the
largest \(d\ge4\) with \(B=m(d)(d-1)\le\frac12\log_2 N\). For all
sufficiently large \(N\) this gives
\[
  B\asymp\log N,\qquad d\asymp\frac{\log N}{\sqrt{\log\log N}},
  \qquad M=O(dB2^B)=o(N).
\]
The bounded ratio of consecutive budgets proves the first estimate.
For the second, \(B\asymp d\sqrt{\log d}\) implies
\(\log d\asymp\log B\). All choices use only integer comparisons.

Pad to order \(N\) by replacing one directed vertex by a forced path
with all incoming arcs at its start and outgoing arcs at its end, or
by adjoining an identity block in the permanent case. Contracting the
path or removing the forced matching edges recovers the original cover
with its weight. To obtain the sparse form keep distinct variables at
all allowed positions and set all others to zero. Specialization of the
allowed entries to the verifier weights and padding constants gives
\(f_{d,m}\). The padded supports still have row and column degree at most three.

\paragraph{The order of the coefficient maps.}
A substitution by constants can mix degrees. For every approximating
circuit of size \(s\), first compute components through degree \(N\) at
each gate by truncated convolution, using \(O((N+1)^2(s+1))\) gates.
Specialize only the isolated degree-\(N\) output and then take its
degree-\(d\) component. Both operations on coefficients are linear.
Thus if the sparse form has degree-component border size \(s\), then
\(\bs_F^{[d]}(f_{d,m})\le C(N+1)^2(s+1)\) with absolute \(C\).
The full polynomial specializes to the sparse one by setting entries
to zero, preserving homogeneous degrees.

By~\eqref{eq:network}, \(\log_2(s+1)\) is at least
\(md^{3/2}/6-O(d+\log N)\). The leading term has order
\((\log N)^{3/2}/(\log\log N)^{1/4}\). All thresholds used to absorb
the error are absolute, as required.
\end{proof}

\end{document}